\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.06in]{geometry}
\usepackage{amsmath,amsfonts,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}

\allowdisplaybreaks[2]
\hypersetup{pdftitle={A pseudopolynomial algorithm for maximum lateness with equal first operation and exact delay},pdfauthor={Joshua Wicoff},pdfkeywords={coupled tasks, exact delay, maximum lateness, ordered pushdown automata}}
\title{\vspace{-1.2cm}\Large\bfseries A pseudopolynomial algorithm for maximum lateness with equal first operation and exact delay}
\author{Joshua Wicoff\\[3pt]\small Independent Researcher\\[-1pt]
\small \href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad
\href{mailto:joshuawicoff@gmail.com}{joshuawicoff@gmail.com}}
\date{\small 31 December 2026\quad /\quad Preprint v1.0\quad /\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\begin{abstract}
\noindent Each job needs two operations on one machine. The first operation and the mandatory wait have the same duration for all jobs. The second durations may differ and may be zero. We give a pseudopolynomial algorithm to minimize maximum lateness without a supplied partition into roles or a prescribed schedule length. A backward exchange argument restricts the possible roles as deadlines are crossed. Intervals of deadlines then represent the pending jobs in two stacks whose restricted access permits a polynomial reachability test.
\end{abstract}
\noindent{\small\textbf{Keywords}\quad coupled tasks, exact delay, maximum lateness, ordered pushdown automata.}

\section*{Problem and result}
On a single machine schedule $n$ jobs with first starts $s_i\ge0$. Job $i$ occupies exactly the half-open intervals
\[
   [s_i,s_i+p),\qquad [s_i+2p,s_i+2p+b_i).
\]
Operations are nonpreemptive and occupation intervals must be pairwise disjoint. The common positive integer $p$ and the nonnegative integer lengths $b_i$ are inputs. Starts may be real. A zero second operation occupies the empty set, including when its time lies inside another operation. Its completion at $s_i+2p$ still counts. This is the convention of the deadline-feasibility formulation in \cite{zoo}.

\begin{theorem}
For $n\ge1$ and signed integer or binary rational due dates $d_i$, a schedule minimizing
\[
 L_{\max}=\max_i(s_i+2p+b_i-d_i)
\]
can be found in time polynomial in the input bit length and $U=2np+\sum_i b_i$.
\end{theorem}

This answers the pseudopolynomial question of Kubiak \cite[Section~6]{kub} under the stated convention. Kubiak's backward terminal exchange for given roles is our starting point. We show how to choose the roles while scheduling backwards, and how to compress the pending jobs into two ordered stacks. Section~5 gives the needed polynomial reachability argument directly, following the generalized pushdown approach of Atig \cite{atig}. This upper bound leaves open hardness in the binary input model, including the distinct reduction question in \cite{zoo}.

\section{Four kinds of block}

Fix an integer lateness bound $L$ for integral due dates. Write $D_i = d_i + L$, $w_i = 2p + b_i$ and $q_i = D_i - w_i$. Job $i$ must start by $q_i$. Reject if some $q_i < 0$. Call the jobs with $b_i = 0$ zero jobs, those with $0 < b_i \le p$ short, and those with $b_i > p$ long. Positive jobs are short or long.

Read first starts chronologically. The four block types below specify first-start offsets from a block's beginning and the span to its next machine boundary. The second starts are always exactly $2p$ after the respective first starts.

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Block (in start order)& Starts & Span & Completions\\
\midrule
Detached zero $z$ & $0$ & $p$ & $2p$\\
Positive singleton $j$ & $0$ & $w_j$ & $w_j$\\
Positive $j$, gap zero $z$ & $0,p$ & $w_j$ & $w_j,3p$\\
Short $i$, positive $j$ & $0,p$ & $p+w_j$ & $w_i,p+w_j$\\
\bottomrule
\end{tabular}
\end{center}
A gap zero can complete after its block ends. A positive pair has a short first member because its tail must finish by the second tail's start.

To prove completeness, remove a leading zero as soon as its first operation finishes. Its empty second operation has no effect on occupation. If a positive job $i$ begins at $0$, any subsequent first operation before $w_i$ must fill $[p,2p)$ exactly. If the follower is zero the positive tail then excludes every other start before $w_i$. If the follower is positive its own tail starts at $3p$, forcing $b_i \le p$. No further length-$p$ first operation fits between the two tails because $b_i > 0$. This proves the parsing by induction. Conversely concatenating the stated blocks causes no conflict. Removing all gaps between blocks and before the first can only advance completions. Thus compact schedules suffice, with integer starts and total machine span $H \le U$. A late empty completion need not be inside $H$.

Call $j$ in every positive block the terminal, with role $B$. In a positive pair the short first member $i$ has role $A$. A long job is always $B$. All positive jobs in a block complete by its end. The zero names can be assigned by nondecreasing $D$ to the zero starts in chronological order. Exchanging an inversion preserves both deadlines because the completion offset is always $2p$.

\section{Which roles can remain undecided}

Give each short job a distinct rank from $1$ upwards, increasing in $b$ and then in its index. Rank the long jobs separately in the same manner. Among feasible compact schedules choose one minimizing $H$ and, subject to that, the sum of ranks of short $B$ jobs. At a block boundary $t$ consider the prefix ending at $t$. Its remaining positive jobs with $D \ge t$ are called free. In a backward traversal the suffix has already been removed.

\paragraph{Terminal order.} Whenever the last block of this prefix is positive, we can insist that its terminal is the largest ranked free long $B$ if any, and otherwise the largest ranked free short $B$. Indeed the last $B$ is free. Interchange it with the specified earlier $B$, retaining the other occupants of both blocks. The earlier block shortens or stays the same. The last block lengthens by the same amount and still ends at $t$. Both terminals meet their deadlines, and every other first start weakly advances. This also covers either gap containing a zero. Work backwards fixing successive blocks, skipping detached zeros. The two minimized quantities are unchanged. This is the terminal exchange of Kubiak~\cite[Section~5]{kub} with the empty-tail cases made explicit.

\paragraph{Free roles.} Every free $A$ has larger rank than every free short $B$. Otherwise exchange a lower-ranked free $A$ with a higher-ranked free short $B$ in their two positions. The $B$ position weakly shortens, and an $A$ position has fixed contribution $p$. Both changed jobs complete by $t$, even in the same block. All other starts weakly advance. A strict shortening contradicts minimal $H$. At equal lengths we decreased the secondary sum.

\paragraph{Partner whose deadline is below the boundary.} Remove the last $B$ from consideration in a positive pair. Let $f$ be the maximum rank of the other free short $B$ jobs, or $0$ if none. If the current $A$ job $i$ has $D_i < t$, then its rank exceeds $f$. Otherwise put the earlier free $B$ of rank $f$ into the current $A$ position and $i$ into that earlier $B$ position. Job $i$ begins earlier and still meets its latest start. Its replacement as $A$ completes by $t$. The $B$ position weakly shortens. This again contradicts one of the two minimum conditions. This argument is needed because $i$ was not free at $t$.

These assertions hold simultaneously in the terminal-ordered minimizing schedule. The two role arguments use only the two minima, which the terminal ordering preserves.

\section{Exact backward test before compression}

Try each integer $H$ between $0$ and $U$. Set $t = H$. Maintain sets of free short and long $B$ jobs and the count $F$ of free $A$ jobs. All remaining positive jobs outside those sets and the free $A$ pool have $D < t$. Initially all jobs with $D \ge H$ and positive tails enter. All longs enter $B$. Guess a threshold $h$ for the short arrivals, assigning ranks $\le h$ to $B$ and the rest to $A$. Require $h$ to be the actual maximum short $B$ rank, with empty maximum $0$. The zero jobs have a separate remaining count and are taken in reverse due date order.

At $t$ choose a detached zero or a positive block. For a detached zero put $u = t - p$ and check $u + 2p \le D_z$. For a positive block remove the maximum free long $B$, or if none the maximum free short $B$. If neither exists this choice fails. Denote that job by $j$. Its deadline at $t$ is already secured. For a singleton or a gap containing a zero put $u = t - w_j$, checking $u + 3p \le D_z$ if the zero is used. Decrement the zero count once whenever a zero is taken, requiring one available.

For a positive pair put $u = t - p - w_j$. Choose between two alternatives. One may use any free $A$ when $F$ is positive and decrement $F$. Independently of whether $F$ is positive, one may instead guess a short job $i$ with $D_i < t$ and $q_i \ge u$, of rank above $f$, where $f$ is the remaining maximum free short $B$ rank after removing $j$. In the second alternative call $i$ the exception. It belongs to the new interval $u \le D < t$, since $D_i \ge u + w_i$. No positive job with $D < t$ could have been used in a block starting at or after $t$. The exception is therefore unused.

Reject $u < 0$. In every transition use $f$ for the remaining maximum short $B$ rank, unchanged for a detached zero. Release all positive jobs with $u \le D < t$ except the exception, if any. Insert all new longs into $B$. Guess $h \ge f$ and add new shorts of ranks $\le h$ to $B$ and the others to $F$. Require $h$ to be the updated short $B$ maximum. Nothing previously assigned is reclassified. Set $t = u$. At $t = 0$ require both $B$ sets empty, $F = 0$ and all zero jobs used.

Every accepting path gives legal blocks. The release intervals together with initialization are disjoint, cover all positive-job deadlines at termination and exclude every already used exception. A free $A$ may be chosen by any identity in that pool, because it fits all earlier $A$ positions. Conversely the minimizing schedule of Section~2 gives a path using its actual $H$, its true roles when released, and its successive maximum ranks. In particular the free-role inequality forces the threshold split at every arrival. Thus the test is exact. Its apparent subset storage is removed next.

\section{An interval representation of a priority queue}

Use the same representation for each $B$ set, with its own ranks. Consider consecutive arrival intervals $[u,t)$, starting with $[H,\infty)$. In one class let $f$ be the maximum pending rank after the optional removal and before the new arrivals. The update always includes every new rank $\le f$. More precisely it inserts the arrivals through a cutoff $h \ge f$, except possibly one job of rank $> f$, and the new maximum equals $h$. This holds for shorts by Section~3. For longs use all arrivals, no exception and $h$ equal to their maximum together with $f$.

Each record has a deadline interval $I$, a cutoff $c$, the cutoff $e$ of the record immediately below it ($0$ if absent), and at most one exceptional job $x$. It represents exactly the class jobs with $D$ in $I$ and rank $\le c$, omitting $x$. Its maximum $c$ is attained and $c > e$. Any stored exception has rank $> e$. Records run from older intervals at the bottom to newer ones at the top, with strictly increasing cutoffs. Except when the structure becomes empty the records cover consecutive intervals. Empty initial or intervening batches while the structure is empty may be forgotten. No job in a forgotten batch is pending.

\paragraph{Insertion.} If $h > f$, create a new top record for the arrival interval with $c = h$, $e = f$ and the possible exception. Rank $h$ must occur among its admitted jobs. If $h = f > 0$, extend the top interval downward to include the new batch. All ranks through $f$ in the batch entered, so the old exception is the only one needed. If $h = f = 0$ there is nothing to keep. Count the new $A$ jobs independently from the arriving batch.

\paragraph{Removal.} The top rank $c$ is the requested job. Scan its record's interval for the greatest rank $g$ strictly below $c$ present under its exception rule, taking $0$ if none. If $g > e$, replace $c$ by $g$. Otherwise discard the top record. When $e > 0$ extend the record below over the discarded interval. Indeed, after removal all surviving ranks there are $\le e$, and every rank $\le e$ in that interval survives because $c > e$ and the exception, if any, exceeds $e$. Thus the merge cannot restore a removed job. When $e = 0$ the whole structure is now empty. In every case the maximum after removal is $\max(g,e)$.

Induction proves the representation, including batches merged repeatedly after earlier removals. A record uses two bounded endpoints or an infinity sentinel, two ranks and one job name. All its tests use scans of the input. Crucially the number of possible single records is polynomial in $n$ and $U$, even though the number of stacks of records may be exponential.

\section{Why two stacks have polynomial reachability here}

Keep each current top record, or an empty flag, in finite control. Only lower records are stored on its stack. On a new top, push the old one if it exists. On a merge with $e > 0$, pop the lower record and update it in control. There is no need to inspect a hidden record on insertion. A pop from the hidden short stack occurs only when there is no pending long job, since a long $B$ otherwise takes priority. Perform removals before arrivals. Thus while long jobs are pending the hidden short stack can only receive blind pushes. This is the ordered-stack restriction.

The controls store a constant number of records, times, indices, ranks, counts and operation flags. All range over polynomially many possibilities. Scans and comparisons can be compiled by enumerating legal finite transitions with their block choices. The transition list and both alphabets have polynomial size. Here is a direct version of the generalized pushdown argument, so that no assumption about unrestricted two-stack reachability is needed.

\paragraph{Segment rules.} Use control boundaries with no long job pending. Take initialization as a separate first step from empty structures. From any ordinary boundary perform one block and continue through successive blocks until the first next boundary with no pending long job. The intervening part may be empty. Initialization similarly continues until no long is pending. In an accepting computation these segments cover the whole run. At most the first block of a segment can pop a hidden short record, and that pop precedes any hidden short push. All further access to short information uses the record in control and blind pushes.

Protect the hidden short stack with a bottom symbol. For each entry control $r$, top hidden symbol $X$ and exit control $s$, describe this segment as replacing $X$ by a word $W$ in top-first order. Simulate the segment with a one-stack machine using just the long stack. The first block can consume $X$ if required (never the bottom marker). If it does not, output $X$ first, before any pushed records. Output every hidden short push in order. Below $X$ nothing is inspected. The resulting output reversed is $W$. An extra final rule pops the bottom marker into a distinguished accepting state only when all terminal conditions hold. This description also covers a segment with no short-stack change.

\paragraph{Polynomial grammars.} The segment simulator knows $r$, $X$, $s$, the guessed first pop behavior checked on that first step, and the current control. It starts and ends with empty long storage. Use a long bottom marker removed at the prescribed exit. Split steps so that each replaces a long symbol $Y$ by at most two symbols and emits a bounded word $v$. For controls $\alpha,b$ use a grammar variable $[\alpha,Y,b]$ for outputs up to first removal of $Y$ and all its replacements, without touching the lower stack. A step from $\alpha$ to $c$ popping $Y$ gives $v$ for $b = c$. A replacement by $Z$ gives $v$ followed by $[c,Z,b]$. A replacement by $ZT$, top $Z$, gives $v$ followed by $[c,Z,d]$ and $[d,T,b]$ for each $d$. Cutting a run at the first return from $Z$ proves both directions by induction. Reverse each production's right side, including terminal words, to generate top-first replacements. The total grammar size over all triples $r,X,s$ is polynomial.

\paragraph{Finite saturation.} Start with no edges on the boundary controls, including initial and final states. An edge $r\xrightarrow{X}q$ means there is a run that removes $X$ with its descendants and ends in $q$, without touching lower symbols. For each segment rule from $r$ reading $X$ and entering $s$, add this edge whenever a word of its replacement grammar labels a current path from $s$ to $q$. Include the final bottom pop as a rule with empty replacement. Empty words allow $s = q$.

To test the path condition, binarize the grammar and maintain facts ($A,i,j$) meaning nonterminal $A$ generates the label of a graph path from $i$ to $j$. Seed empty productions on identical vertices and terminal productions on matching edges. Close under unit rules and binary rules by joining at an intermediate vertex. This finite calculation is polynomial. Repeat the outer edge additions to a fixed point. There are at most the number of hidden symbols times the square of the number of boundary controls possible edges.

Every added edge is sound by concatenating its segment and the previously proved removals along the path. Conversely, in a run removing $X$ for the first time together with all its replacements, cut after the first segment and then at first returns from successive symbols of $W$. Each subrun has fewer segments. Induction shows that the fixed point records the run. Starting with the bottom marker only, an initial-to-final edge on that marker therefore decides acceptance.

\section{Optimization and recovery}

Record first-derivation witnesses for the graph and grammar facts and the scheduling choices for each simulator transition. Reverse the segment outputs back to chronological push order in the backward traversal. Replay from $H$, maintaining actual names in the free $A$ pool, assigning zeros by reverse due order, and recording each block start $u$. Listing these blocks from earliest to latest gives the schedule. An accepting trace uses at most $n$ blocks because each uses at least one previously unused job. With bounded administrative steps per block, witness expansion is polynomial. Scans can be precomputed in transition generation.

For $n \ge 1$ binary search the integer $L$ from $\max_i(w_i-d_i)$ to $U-\min_i d_i$. The lower bound follows from nonnegative starts, the upper bound from processing the jobs serially. Feasibility is monotone in $L$, and compactness in Section~1 ensures an integral optimum. Empty input has trivial feasibility. The search uses polynomially many bit operations per arithmetic comparison and logarithmically many decision calls in the interval width. Each call tries at most $U + 1$ machine spans. Together with Sections 4--5 this is pseudopolynomial in the original input, with no restriction on the number of distinct long lengths. No claim is made about polynomial time in binary input length alone.

\paragraph{Rational due dates.}
Keep $p,b_i$ integral. Compact schedules have integral completions regardless of due dates. Within each block the span and every completion offset are at most the sum of $w_i$ over its members, including either kind of zero. Thus all compact completions are at most $U$. The optimum is among
\[
  \{m-d_i:1\le i\le n,\ 0\le m\le U,\ m\text{ integral}\}.
\]
Sort these at most $n(U+1)$ candidates and binary search. In each decision use $D_i=\lfloor d_i+L\rfloor$, exact for integral completions. Rational comparisons and floors have polynomial bit cost. This avoids scaling processing times by the due date denominators and completes the proof.

\paragraph{Two boundary examples.}
At $p=4$ with $(b_i,d_i)$ equal to $(1,9)$ and $(4,16)$, testing $L=0$ forces the first job to start at zero. A pair in that order finishes at 16. The reverse pair finishes at 13 but violates the first job's deadline. Three detached zero jobs at $p=4$ may start at $0,4,8$. The machine is free at 12 although completions occur at $8,12,16$.

\section*{Authorship and disclosures}
Joshua Wicoff directed the research and approved public release. OpenAI's GPT Astra generated the proofs and manuscript and performed the mathematical checks, including a separate AI review. No independent human verification of the proofs is claimed. The author received no external funding and declares no competing interests.

\end{document}